\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{microtype,fancyhdr,xcolor}
\definecolor{link}{RGB}{26,72,105}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Two Frequencies Determine the Absolute Stability Margins of a Class of Discrete-Time Lur’e Systems},pdfauthor={Bourbaki},pdfsubject={Optimization and control},pdfkeywords={absolute stability, slope restrictions, period three, peak gain}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\NN}{\mathbb N_0}
\newcommand{\ii}{\mathrm i}
\newcommand{\calF}{\mathcal F}
\newcommand{\calA}{\mathcal A_\lambda}
\newcommand{\calG}{\mathcal G}
\newcommand{\Gb}{G_{\mathrm b}}
\newcommand{\Kb}{K_{\mathrm b}}
\newcommand{\Ko}{K_{\mathrm o}}
\newcommand{\ko}{\kappa_{*,2}^{\mathrm{odd}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\wt}[1]{\norm{#1}_\lambda}
\newcommand{\eps}{\varepsilon}
\newcommand{\ord}{\preceq}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\cipath}{https://github.com/continuable-intelligence/continuable-intelligence-mathematical-results/blob}
\title{\vspace{-18pt}\bfseries\Large
Two Frequencies Determine the Absolute Stability Margins\\[3pt]
of a Class of Discrete-Time Lur'e Systems}
\author{Bourbaki\\[2pt]
  \small\href{mailto:faustus1564@gmail.com}{\texttt{faustus1564@gmail.com}}}
\date{December 31, 2026}
\begin{document}
\maketitle
\begin{abstract}
For \(G(z)=(11z+6)/(10z^2+18z+9)\) in positive feedback, the
uniform \(\ell^\infty\) gain is finite exactly when \(\kappa<37/17\).
We allow all static scalar nonlinearities vanishing at zero with
secant slopes in \([0,\kappa]\), without assuming odd symmetry.
For the same class the margin is \(73/34\) in every \(\ell^s\),
\(1\le s<\infty\). On an open neighborhood of this plant in an
exponentially weighted impulse-response norm, the peak margin is
\(1/G(1)\) and the finite-exponent margin depends only on
\(G(e^{2\pi\ii/3})\). For \(\Delta=1-\kappa G(1)\) with
\(0<\Delta\le1/2000\), the peak gain is exactly \(1/\Delta\).
A seven-sample contraction controls finite-exponent gains. At their
critical slope every response to a vanishing disturbance tends to
zero or converges in phase to a three-cycle. The peak estimate uses
global monotonicity to compare first crossings at two scales.
Allowing a separate interpolant on each window of fixed length
\(L\ge7\) lowers the peak margin to the finite-exponent margin.
\end{abstract}

\section{Introduction}\label{sec:intro}
A nonzero periodic response has bounded amplitude but infinite
\(\ell^s\) norm for every finite \(s\). Can a decaying disturbance produce such a
response even when the peak gain is uniformly bounded over the entire
slope class? Consider the plant
\begin{equation}\label{eq:base}
 \Gb(z)=\frac{11z+6}{10z^2+18z+9}
\end{equation}
in positive feedback, with \(z^{-1}\) denoting a unit delay.
For \(73/34\le\kappa<37/17\), a disturbance with an exponentially
decaying tail can produce a three-cycle, yet a single peak-gain bound
holds for all admissible nonlinearities. We determine how both
endpoints vary under perturbations of the plant.

\subsection{Problem and prior results}
Let \(G(z)=\sum_{j\ge1}g_jz^{-j}\) be a real strictly causal filter with
\(\sum_{j\ge1}|g_j|<\infty\).
For \(\kappa\ge0\), write \(\calF_\kappa\) for the functions
\(\phi:\R\to\R\) satisfying
\begin{equation}\label{eq:secant}
 \phi(0)=0,\qquad 0\le \phi(b)-\phi(a)\le \kappa(b-a)
 \quad(a<b).
\end{equation}
On \(\NN=\{0,1,\ldots\}\) consider the zero-state loop
\begin{equation}\label{eq:loop}
 x=Gu,\qquad y=x+d,\qquad u_t=\phi(y_t).
\end{equation}
The same static function acts at all times. Strict causality determines
the solution recursively for any real input sequence \(d\), without any
summability hypothesis on the output. For \(1\le s\le\infty\) set
\begin{equation}\label{eq:def}
 \Gamma_s(G,\kappa)=
 \sup_{\substack{\phi\in\calF_\kappa\\0\ne d\in\ell^s(\NN)}}
 \frac{\norm y_s}{\norm d_s},\qquad
 \kappa_{*,s}(G)=\sup\{\kappa\ge0:\Gamma_s(G,\kappa)<\infty\}.
\end{equation}
An output outside \(\ell^s\) gives an infinite ratio. We call \(\Gamma_\infty\)
the peak gain and write \(\kappa_*=\kappa_{*,2}\).

For \(\Gb\), Kharitenko and Scherer \cite[Sec.~III-F]{KS} reported scalar
instability for \(\kappa\ge2.1471\) in their study of the exactness of the
O'Shea--Zames--Falb test under a Kronecker lifting. The scalar margin is
distinct from the margin of the lifted class. Kharitenko
\cite[Example~2 and Appendix~A]{Kh} developed a full-block test based on
similarly ordered signals, reporting a numerical value of \(2.1466\)
and providing a rational stability certificate at \(\kappa=2\).
For related approaches using multipliers or lifted interpolation see
\cite{CHZAW,VL}.

SOTA PROJECT denotes \(\Gb\) by \(G_1\). Their clipped ramp
\cite{CI3} attains the least slope bound admitting a nonzero
three-cycle, \(73/34\). Together with the rational certificate in
\cite[Theorem~1]{CIint}, this gives
\begin{equation}\label{eq:interval}
 \frac{107}{50}\ \le\ \kappa_{\rm abs}(\Gb)\ \le\ \frac{73}{34}.
\end{equation}
SOTA PROJECT subsequently proved that the upper endpoint is exact
\cite[Theorems~1 and~10]{CIexact}. Their two-input \(\ell^2\) estimate
on finite prefixes allows an additive constant depending on \(\phi\).
Corollary~\ref{cor:two} recovers this result for \(\Gb\) and extends it
to a family of plants.

The period-three upper bound also follows, for this plant, from the
frequency construction of Seiler and Carrasco
\cite[Proposition~1]{SC}. Take their plant to be \(-G\) to
convert the feedback sign and put \(\alpha=2,\ \beta=T=3\). The resulting candidate is
\begin{equation}\label{eq:K}
 K(G)=\left(\Re G(\zeta)-\frac{|\Im G(\zeta)|}{\sqrt3}\right)^{-1},
 \qquad \zeta=e^{2\pi\ii/3}.
\end{equation}
We use this expression where the denominator is positive. Factoring
a residual through \(1+z+z^2\) gives a matching bound for arbitrary
trajectories near \(\Gb\). The peak margin depends on the response at
the real cube root of unity, \(z=1\). Section~\ref{sec:curve} tracks
the period-three formula up to its crossing with \(1/G(1)\) along a
one-parameter family.

\subsection{Main results}
Fix \(\lambda=24/25\). Denote by \(\calA\) the real algebra of causal
filters \(F(z)=\sum_{j\ge0}F_jz^{-j}\) with
\(\wt F=\sum_{j\ge0}|F_j|\lambda^{-j}<\infty\).
This is a Banach algebra under convolution by the triangle inequality
and completeness of weighted \(\ell^1\).
All neighborhoods below are relative to its strictly causal subspace.

\begin{theorem}[Exact margins]\label{thm:main}
There is an open neighborhood of \(\Gb\) on which, for every
\(1\le s<\infty\),
\[
 \kappa_{*,s}(G)=K(G),\qquad
 \Gamma_s(G,\kappa)=\infty\quad(\kappa\ge K(G)).
\]
These conclusions hold throughout the explicit family \(\calG\)
defined in Section~\ref{sec:plants}. For \(0\le\kappa<K=K(G)\)
and \(\delta=1-\kappa/K\),
\begin{equation}\label{eq:gains}
 \frac1\delta\le\Gamma_2(G,\kappa)\le\frac{6500}{\delta}.
\end{equation}
For \(\Gb\), \(K=\Kb=73/34\) and the upper bound improves to \(2000/\delta\).
\end{theorem}

\begin{theorem}[Critical dynamics and peak gain]\label{thm:peak}
There is an \(\eta>0\), independent of \(G\in\calG\), such that
\begin{equation}\label{eq:peak}
 (1+\eta)K(G)\le\kappa_{*,\infty}(G)\le\frac1{G(1)}.
\end{equation}
At \(\kappa=K(G)\), each fixed \(\phi\in\calF_\kappa\) admits at most
one nonzero bilateral periodic response with \(d=0\), up to shift.
Its least period is three. Whenever \(d_t\to0\), the output of
\eqref{eq:loop} tends to zero or converges in phase to that response.
In the latter case there is a fixed shift \(j\) of a periodic output
\(y^{\rm per}\) such that \(y_t-y^{\rm per}_{t+j}\to0\).
\end{theorem}

\begin{theorem}[Exact peak margin and gain]\label{thm:sharp}
On an open neighborhood of \(\Gb\),
\begin{equation}\label{eq:peakexact}
 \kappa_{*,\infty}(G)=\frac{1}{G(1)},\qquad
 \Gamma_\infty(G,\kappa)=\infty\quad(\kappa\ge1/G(1)).
\end{equation}
For \(0\le\kappa<1/G(1)\) put \(\Delta=1-\kappa G(1)\). Then
\begin{equation}\label{eq:sharp}
 \frac1\Delta\le\Gamma_\infty(G,\kappa)\le
 \max\{2000,1/\Delta\}.
\end{equation}
In particular the gain is exactly \(1/\Delta\) for \(0<\Delta\le1/2000\).
For the benchmark the margins are
\[
 \kappa_{*,s}(\Gb)=
 \begin{cases}
  73/34 & (1\le s<\infty),\\
  37/17 & (s=\infty).
 \end{cases}
\]
\end{theorem}

The neighborhoods in Theorems~\ref{thm:main} and~\ref{thm:sharp} can
be intersected. Section~\ref{sec:sharp} gives the explicit class
\eqref{eq:newplants} for the latter. Bound~\eqref{eq:peak} holds on
all of \(\calG\).

\paragraph{Comparison with SOTA PROJECT.}
At \(\Gb\), the odd-class \(\ell^2\) margin and the threshold of the
odd O'Shea--Zames--Falb test are both \(37/17\)
\cite[Theorem~19]{CIexact}. Theorem~\ref{thm:odd} extends the margin
formula to nearby plants. Theorem~\ref{thm:sharp} gives the same value
\(37/17\) for the \emph{full} class in \(\ell^\infty\). Its proof
compares first crossings at two scales for one fixed \(\phi\).

For \(\Gb\), SOTA PROJECT uses five-sample quadratic certificates
affine in \(1/\kappa\) \cite[Theorem~10]{CIexact}. The supremum
certified by Kharitenko's test \cite[Eqs.~(7), (9)]{Kh} is \(73/34\)
for every \(N\ge5\) \cite[Theorem~11]{CIexact}. Our seven-sample
estimate uses ordered differences to control all finite exponents.
Proposition~\ref{prop:local} allows a separate interpolant on each
window of fixed length \(L\ge7\). This preserves all finite-exponent
margins but lowers the peak margin of \(\Gb\) from \(37/17\) to \(73/34\).

\section{A family adapted to period three}\label{sec:plants}
\subsection{The factorization}
We seek a coordinate \(v\) for which three consecutive values sum to a
linear combination of the plant output and two inputs. In the frequency
domain this amounts to factoring a residual through \(1+z+z^2\).
For constants \(\gamma>0,\tau>0\) and a real strictly causal \(H\in\calA\)
put
\begin{equation}\label{eq:family}
 P=z+1+\tau+H,\qquad
 X=1+\tau+\tau^2+(\tau-z)H,\qquad G=\gamma XP^{-1}.
\end{equation}
The one-step advance in \(P\) is used only in identities.
The product \(zH\) is causal, so \(X\in\calA\).
The key identity is
\begin{equation}\label{eq:cancel}
 X=(1+z+z^2)+(\tau-z)P .
\end{equation}
Define the reference parameters
\begin{equation}\label{eq:reference}
 \gamma_0=\frac{59}{73},\qquad \tau_0=\frac{34}{59},\qquad
 m_0=\frac{66}{295},\qquad n_0=\frac{19053}{34810},\qquad
 H_0(z)=\frac{n_0}{z+m_0}.
\end{equation}
Here \(H_0\) denotes the reference filter. We use \([F]_j\) for a
coefficient when a filter already has a subscript.
The family \(\calG\) consists of \eqref{eq:family} with arbitrary
\(\gamma>0\) and
\begin{equation}\label{eq:box}
 |\tau-\tau_0|\le\eps,\qquad \wt{H-H_0}\le\eps,\qquad \eps=10^{-3}.
\end{equation}
All terminating decimals in bounds denote exact rational numbers.

\begin{lemma}\label{lem:bounds}
At the reference parameters, \eqref{eq:family} gives \(\Gb\).
Throughout \(\calG\), \(P^{-1}\) and \(G\) are strictly causal elements
of \(\calA\), and
\begin{gather}
 0.575<\tau<0.578,\qquad \wt H<3/4,\qquad
 \wt{P^{-1}}<350/(1-0.7),\qquad \wt X<3.1,\label{eq:bounds}\\
 P(1)>2,\qquad G(1)>0,\qquad
 G(\zeta)=\gamma(\tau-\zeta),\qquad K(G)=1/(\gamma\tau).
 \label{eq:freq}
\end{gather}
\end{lemma}
\begin{proof}
Write \(P_0,X_0\) for the reference filters in \eqref{eq:family}.
Substitution gives
\[
 P_0^{-1}=\frac{z+m_0}{z^2+1.8z+0.9},\qquad
 X_0=c+\frac45 H_0,\quad c=\frac{803}{590},\qquad
 \gamma_0 X_0P_0^{-1}=\Gb .
\]
The first two bounds in \eqref{eq:bounds} follow from \eqref{eq:box} and
\(\wt{H_0}=n_0/(\lambda-m_0)\).
Put \(r=\sqrt{0.9}\) and choose \(\theta\in(0,\pi)\) with
\(\cos\theta=-0.9/r\). The coefficients of
\((1+1.8z^{-1}+0.9z^{-2})^{-1}\) are
\(r^j\sin((j+1)\theta)/\sin\theta\), where \(\sin\theta=1/\sqrt{10}\).
Consequently
\[
 \wt{P_0^{-1}}\le \frac{(1+m_0/\lambda)\sqrt{10}}{\lambda-r}<350 .
\]
For example, \(r<0.9487\) and \(\sqrt{10}<19/6\) suffice. Since
\(\wt{(P-P_0)P_0^{-1}}<2\eps\cdot350=0.7\), the Neumann series for
\(P^{-1}=P_0^{-1}(1+(P-P_0)P_0^{-1})^{-1}\) proves strict causality
and the asserted bound. Also
\[
 \wt X\le1+\tau+\tau^2+(\tau+\lambda)\wt H<3.1.
\]
Here we used \(\wt{zH}=\lambda\wt H\).
We have \(H(1)\ge n_0/(1+m_0)-\eps>0\), hence \(P(1)>2\), and
\(X(1)\ge 1+\tau+\tau^2-(1-\tau)\wt H>0\).
Evaluating \eqref{eq:cancel} at \(\zeta\) proves \eqref{eq:freq}.
\end{proof}

\subsection{An open set of plants}
\begin{proposition}\label{prop:open}
The family \(\calG\) contains a neighborhood of \(\Gb\) in the
strictly causal subspace of \(\calA\).
\end{proposition}
\begin{proof}
For a real strictly causal \(G\) near \(\Gb\), set
\[
 \gamma=-2\Im G(\zeta)/\sqrt3,\qquad
 \sigma=\Re G(\zeta)+\Im G(\zeta)/\sqrt3,\qquad
 \tau=\sigma/\gamma.
\]
Both \(\gamma\) and \(\sigma\) are positive near the reference point,
and \(G(\zeta)=\sigma-\gamma\zeta\). In the variable \(w=z^{-1}\) define
\begin{equation}\label{eq:inverse}
 F(w)=\frac{\gamma-\sigma w+wG(z)}{1+w+w^2},\qquad
 H=z(\gamma/F-1)-1-\tau .
\end{equation}
The numerator vanishes at the two roots of the denominator, by the
frequency identity and reality. To justify continuous division, work in
the complexified algebra. If \(A(w)=\sum a_jw^j\) vanishes at \(1/\alpha\)
with \(|\alpha|=1\), then
\[
 [A/(1-\alpha w)]_k=-\sum_{j>k}\alpha^{k-j}a_j,\qquad
 \wt{A/(1-\alpha w)}\le \frac{\lambda}{1-\lambda}\wt A .
\]
The bound follows by summing first over \(0\le k<j\).
After division by one factor the other root remains a zero. The two
divisions therefore give a continuous, real-valued coefficient map for
\(F\).

At the reference point \(F=z\gamma_0/P_0\) has inverse
\(P_0/(\gamma_0 z)\in\calA\). Invertibility persists locally and inversion
is continuous by the Neumann series. Since
\(F=\gamma-(\gamma+\sigma)w+O(w^2)\), the expression for \(H\) in
\eqref{eq:inverse} is strictly causal and depends continuously on \(G\).
It recovers \(H_0\) at the reference point. Substitution gives
\(P=z\gamma/F\) and \(G=\gamma X/P\) by \eqref{eq:cancel}.
Thus \eqref{eq:box} holds in a neighborhood.
\end{proof}

For example, take \(\gamma=\gamma_0,\ \tau=\tau_0\) and
\(H=H_0+a\lambda^Lz^{-L}\) for any integer \(L\ge1\) and
\(|a|\le10^{-3}\). Theorem~\ref{thm:main} gives the same margin
\(73/34\) for every such delay. The permitted coefficient decreases
with \(L\).

\subsection{The time-domain identity}
Extend zero-state signals by zero to negative times and set
\begin{equation}\label{eq:variables}
 v=\gamma P^{-1}u,\qquad p=\gamma u,\qquad
 q=y/\tau-p,\qquad q^0=x/\tau-p.
\end{equation}
Then \(v_0=0\), so \(Pv=p\) also holds across the initial boundary.
From \eqref{eq:family} and \eqref{eq:cancel} we obtain
\begin{align}
 x&=Xv,\qquad p=zv+(1+\tau)v+Hv,\qquad
 q^0=-zv+(v-zHv)/\tau,\label{eq:forms}\\
 v_i+v_{i+1}+v_{i+2}&=\tau q_i+p_{i+1}-d_i,\label{eq:three}\\
 v_{i+3}&=v_i+p_{i+2}-p_{i+1}+
          \tau(q_{i+1}-q_i)+d_i-d_{i+1}.\label{eq:step}
\end{align}
These are pointwise identities on one-sided trajectories, as all
causal convolutions have finite sums at each time. They also hold for
bounded bilateral signals by absolute summability.

For the benchmark, one can see the coordinate directly. A realization is
\[
 x_{t+1}=(-18x_t+w_t+11u_t)/10,\qquad w_{t+1}=-9x_t+6u_t .
\]
The row vector \((10,8)/73\) times \(I+A+A^2\) equals \((1,0)\),
where \(A\) is the zero-input state matrix. Thus taking
\(v_t=(10x_t+8w_t)/73\) makes the state term in \eqref{eq:three} equal to
\(x_t\). With \(r_t=x_t-cv_t\) we have
\begin{equation}\label{eq:state}
 v_{t+1}=v_t/8-5x_t/4+p_t,\qquad
 r_{t+1}=-m_0r_t+(4n_0/5)v_t .
\end{equation}
In particular, \(H_0v=5r/4\) for zero initial state.

\section{A seven-sample estimate}\label{sec:certificate}
Write \(K=1/(\gamma\tau)\) and allow \(0\le\kappa\le K\), so
\(0\le\delta=1-\kappa/K\le1\).
Take any seven consecutive times and relabel them \(0,\ldots,6\),
retaining the actual history. Define
\begin{equation}\label{eq:window}
 Z_i=\sup_{j\ge0}\lambda^j|v_{i-j}|,\qquad
 M=\max_{0\le i\le6} Z_i,\qquad E=\max_{0\le i\le6}|d_i|.
\end{equation}
The extra label \(\star\) has \(y_\star=p_\star=q_\star=0\).
Write \(P_{ij}=p_i-p_j\), \(Q_{ij}=q_i-q_j\) and \(i\ord j\) if
\(y_i\le y_j\). Then
\begin{equation}\label{eq:order}
 i\ord j\quad\Longrightarrow\quad
 0\le p_j-p_i\le\frac{1-\delta}{\tau}(y_j-y_i),\qquad
 q_j-q_i\ge\frac{\delta}{\tau}(y_j-y_i).
\end{equation}

\begin{lemma}[Window estimate]\label{lem:win}
For every such window,
\begin{equation}\label{eq:windowbound}
 Z_7\le(1-\delta/R)M+B E,
 \quad (R,B)=
 \begin{cases}
 (50,11/5)&\text{throughout \(\calG\)},\\
 (25,295/136)&\text{at the reference parameters}.
 \end{cases}
\end{equation}
Furthermore, if \(\delta=E=0\) and \(v_7=M>0\), then
\begin{equation}\label{eq:equal}
 v_4=M,\quad y_4>y_5\ge0\ge y_6,\quad
 p_5=p_6=0,\quad q_4=q_5,\quad p_4>0 .
\end{equation}
\end{lemma}

The proof uses two estimates. A linear combination of ordered differences
gives strict contraction in most cases. In the two exceptional cases
the only uncontrolled difference is \(P_{45}\). If it arises from a
large output gap, the exact identity \eqref{eq:step} supplies the decrease.

\subsection{Linear combinations and their coefficients}
Table~\ref{tab:rows} lists the linear forms \(L\) and the comparisons that
select them. Use the first true condition, from top to bottom.
For now we bound \(v_7\) for each row separately.

\begin{table}[htbp]
\centering\small
\caption{Ordered differences and certificate data. The last three columns
enter \eqref{eq:check}. The tests in the second column have priority in
the displayed order.}\label{tab:rows}
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.17}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rllrrr@{}}
\toprule
Row & Test & \(L\) & \(D\) & \(m\) & \(e\)\\
\midrule
1 & \(\star\ord6,\ \star\ord5\) & \(4Q_{\star6}+Q_{\star5}\) &4&952&\(5/4\)\\
2 & \(\star\ord6\) & \(4Q_{\star6}+P_{5\star}\) &4&955&\(1\)\\
3 & \(5\ord6\) & \(P_{6\star}+Q_{56}\) &2&754&\(1\)\\
4 & \(5\ord\star\) & \(P_{6\star}+P_{65}+2Q_{5\star}\) &2&858&\(1\)\\
5 & \(3\ord6\) & \(3P_{6\star}+2P_{45}+2Q_{36}\) &5&911&\(4/5\)\\
6 & \(\star\ord4\) & \(P_{6\star}+2P_{65}+4P_{45}+P_{63}+3Q_{\star4}\) &4&904&\(3/4\)\\
7 & \(3\ord4\) & \(P_{65}+7P_{\star5}+4P_{63}+8P_{4\star}+2Q_{34}\) &5&874&\(4/5\)\\
8 & \(5\ord2\) & \(11P_{65}+P_{\star5}+2P_{4\star}+7P_{43}+5Q_{52}\) &11&954&\(10/11\)\\
9 & \(1\ord6\) & \(4P_{6\star}+P_{65}+5P_{43}+4P_{25}+3Q_{16}\) &8&954&\(3/4\)\\
10 & \(0\ord5\) & \(5P_{6\star}+P_{4\star}+11P_{43}+9P_{25}+6P_{61}+3P_{05}\) &11&958&\(0\)\\
11 & otherwise & \(4P_{65}+P_{4\star}+9P_{43}+7P_{25}+5P_{61}+3Q_{50}\) &9&914&\(2/3\)\\
\bottomrule
\end{tabular*}
\end{table}

Write \(L=\sum_{i=0}^6(A_i p_i+B_iq_i)\) after dropping terms at the anchor \(\star\).
Keep \(v\) fixed and evaluate \eqref{eq:forms} at \(\tau_0,H_0\).
Denote the resulting \(p,q^0\) by \(\widehat p,\widehat q^0\).
These comparison signals need not satisfy any order constraints.
With \(b=H_0v\), we have
\[
 b_{i+1}=n_0v_i-m_0b_i,\quad
 \widehat p_i=v_{i+1}+(1+\tau_0)v_i+b_i,\quad
 \widehat q^0_i=-v_{i+1}+(v_i-b_{i+1})/\tau_0 .
\]
In particular \(|b_0|\le\wt{H_0}M\le3M/4\).
Set \(T_i=A_i-B_i,\ T_{-1}=J_7=0\) and, for \(i=6,\ldots,0\), compute
\begin{equation}\label{eq:back}
 \begin{aligned}
 J_i&=A_i+(m_0/\tau_0) B_i-m_0J_{i+1},\\
 C_i&=T_{i-1}+(1+\tau_0)A_i+((1-n_0)/\tau_0)B_i+n_0J_{i+1}.
 \end{aligned}
\end{equation}
Eliminating \(b_6,\ldots,b_1\) gives
\(L(\widehat p,\widehat q^0)=T_6v_7+\sum C_iv_i+J_0b_0\).
Straight substitution of the eleven rows into \eqref{eq:back} gives
\begin{equation}\label{eq:check}
 T_6=D,\qquad
 \left\lceil\frac{1000}{D}\left(\sum |C_i|+\tfrac34|J_0|\right)\right\rceil=m,
 \qquad
 \frac{\sum |A_i|}{D}\le6,\qquad
 \frac{\sum |B_i|}{D}=e\le\tfrac54.
\end{equation}
Here \(0\le i\le 6\). Row 10 has \(B_i=0\) and
\(A=(3,-6,9,-11,12,-12,11)\). The norm
\((\sum |C_i|+3|J_0|/4)/11\) lies strictly between \(0.957\) and \(0.958\).
Appendix~\ref{sec:verify} gives a second calculation and describes how to
search for such rows.

\subsection{Uniform bounds for the perturbed plant}
For a strictly causal \(F\in\calA\) and \(0\le i\le6\),
\[
 |(Fv)_i|\le\wt F M,\qquad |(zFv)_i|\le\lambda\wt F M .
\]
The second estimate uses only \(v_i,v_{i-1},\ldots\). The coefficient
of \(v_{i+1}\) in each of \(p_i,q_i^0\) is independent of the parameters.
It follows from \eqref{eq:forms} that
\begin{align*}
 |p_i-\widehat p_i|&\le 2\eps M,\\
 |q_i^0-\widehat q_i^0|&\le
 \left(\frac{1+0.75\lambda}{0.575^2}+
       \frac{\lambda}{0.575}\right)\eps M\le7\eps M .
\end{align*}
Since \(q_i=q_i^0+d_i/\tau\), equations
\eqref{eq:back}--\eqref{eq:check} yield
\begin{equation}\label{eq:each}
 v_7\le L(p,q)/D+
 \left(\frac{m}{1000}+\left(12+\frac{35}{4}\right)\eps\right)M
 +\frac{e}{\tau}E .
\end{equation}
The coefficient of \(M\) is at most \(0.97875<0.98\) in every row
and at most \(0.93175<0.94\) in rows 5 and 6. Also \(e/\tau<11/5\).
At the reference parameters the perturbation term is zero, so the
corresponding strict upper bounds are \(0.96,0.92\), and
\(e/\tau_0\le295/136\).

\subsection{The order argument}
\begin{proof}[Proof of Lemma~\ref{lem:win}]
For rows 1--4 the selected tests and all preceding failed tests imply
that each difference in \(L\) is nonpositive. In all subsequent rows
we know \(6\ord\star\ord5\). In row 5 the test controls \(Q_{36}\).
In row 6 we have \(6\ord3\) and \(\star\ord4\). Thus in both rows
only \(P_{45}\) can be positive, and its coefficient is at most \(D\).

For row 7 and later, \(6\ord3\) and \(4\ord\star\) also hold.
Row 7 uses \(3\ord4\). For row 8 and later we retain \(4\ord3\).
The next three failed tests successively give \(2\ord5,\ 6\ord1,\ 5\ord0\).
This verifies \(L\le0\) for rows 7--11, including ties. Hence outside
rows 5 and 6, \eqref{eq:each} implies \(v_7\le(1-\delta/R)M+BE\),
strictly when \(M>0\).

In rows 5 and 6 put \(a=\max\{y_4-y_5,0\}\).
If \(a\le M/R\), then \(L/D\le(1-\delta)a/\tau\).
The desired estimate follows from
\[
 0.94+\frac{1-\delta}{50\cdot0.575}<1-\frac{\delta}{50},
 \qquad
 0.92+\frac{1-\delta}{25\tau_0}<1-\frac{\delta}{25}.
\]
Both inequalities are affine in \(\delta\) and hold at 0 and 1.
If \(a>M/R\), then \(y_4>y_5\ge0\ge y_6\).
Apply \eqref{eq:step} with \(i=4\) and use \eqref{eq:order} to obtain
\begin{equation}\label{eq:drop}
 v_7=v_4+P_{65}+\tau Q_{54}+d_4-d_5
 \le M-\delta a+2E\le(1-\delta/R)M+BE .
\end{equation}
Reflecting the signals and replacing \(\phi(s)\) by \(-\phi(-s)\)
gives the same estimate for \(-v_7\). Now
\(Z_7=\max\{|v_7|,\lambda Z_6\}\) and \(\lambda\le1-\delta/R\).

If \(\delta=E=0\) and \(v_7=M>0\), the preceding strict bounds force
the large-gap case. Equality in \eqref{eq:drop} requires
\(v_4=M,\ P_{65}=Q_{54}=0\). The signs of \(y_5,y_6\) give
\(p_5=p_6=0\), and \(p_4=(y_4-y_5)/\tau>0\).
\end{proof}

\section{Sharp margins for finite exponents}\label{sec:gain}
\subsection{The uniform estimate}
Assume \(0\le\kappa<K\) and write \(\rho=1-\delta/R<1\). Define
\[
 e_t=\max_{0\le j\le6}|d_{t-j}|,\qquad
 k_j=\rho^{\lfloor(j-1)/7\rfloor}\quad (j\ge1).
\]
Use the actual zero prehistory, including for windows straddling time zero.
Lemma~\ref{lem:win} and induction give
\begin{equation}\label{eq:convolution}
 Z_t\le \rho\max_{1\le i\le7}Z_{t-i}+B e_{t-1}
       \le B\sum_{j\ge1} k_je_{t-j}.
\end{equation}
Indeed \(\rho k_j\le k_{j+i}\) for \(1\le i\le7\). Each shifted sum
therefore fits under the tail starting at index 2, and \(k_1=1\)
covers \(e_{t-1}\). These sums are finite at each fixed \(t\).

For \(1\le s\le\infty\) we have
\(\norm e_s\le7^{1/s}\norm d_s\), with \(7^{1/\infty}=1\), and
\(\sum_{j\ge1}k_j=7R/\delta\). As
\(|x_t|\le\wt X Z_t\), convolution with \(k\) gives
\begin{equation}\label{eq:general}
 \norm y_s\le
 \left(1+\wt X B\,\frac{7R}{\delta}\,7^{1/s}\right)\norm d_s .
\end{equation}
At the reference parameters one may use
\(\wt{X_0}\le c+3/5\). Inserting \(\sqrt7<8/3\) and \(\delta\le1\)
into \eqref{eq:general} gives the constants
\(19099/3<6500\) for \(\calG\) and \(202577/102<2000\) for \(\Gb\)
as bounds on \(\delta\Gamma_2\).

\subsection{A sharp periodic obstruction}
Let \(u^*\) be the bilateral periodic repetition of \((1,0,0)\),
starting at time zero, and \(y^*=Gu^*\) its bilateral steady response.
On three-periodic sequences the advance \(z\) has eigenvalues
\(1,\zeta,\bar\zeta\). By \eqref{eq:freq} the output
\((G-\gamma(\tau-z))u^*\) is constant, since its two nonconstant
Fourier coefficients vanish. Thus
\begin{equation}\label{eq:triple}
 y^*_0-y^*_1=\gamma\tau,\qquad
 y^*_1-y^*_2=\gamma,\qquad
 y^*_0+y^*_1+y^*_2=G(1).
\end{equation}
At \(z=1\), \eqref{eq:cancel} gives \(X(1)+(1-\tau)P(1)=3\). Hence
\begin{equation}\label{eq:shape}
 y^*_1=\frac{\gamma}{P(1)},\quad
 y^*_0>y^*_1>0>y^*_2,\quad -y^*_2=(P(1)-1)y^*_1>y^*_1.
\end{equation}
With \((s)_+=\max(s,0)\), the nonlinearity
\(\phi_*(s)=K(s-y^*_1)_+\) belongs to \(\calF_K\) and gives
\(\phi_*(y^*_t)=u^*_t\). For \(\Gb\) this gives the three-cycle of
\cite{CI3}. Here we retain the unbounded ramp. Clipping it at
height one leaves all three feedback samples unchanged.
\begin{equation}\label{eq:exactcycle}
 (y^*_0,y^*_1,y^*_2)=(1980,722,-1461)/2701,\qquad
 \phi_*(s)=\frac{73}{34}\left(s-\frac{722}{2701}\right)_+ .
\end{equation}

Now restrict \(u^*,y^*\) to \(t\ge0\). With the zero-state convolution
in \eqref{eq:loop}, use the disturbance
\begin{equation}\label{eq:tail}
 d_t^*=y_t^*-\sum_{j=1}^t g_j u^*_{t-j}
       =\sum_{j>t}g_j u^*_{t-j},\qquad
 |d_t^*|\le\lambda^{t+1}\wt G ,
\end{equation}
where the last sum uses the bilateral prehistory. It belongs to every
finite \(\ell^s\), whereas the resulting output \(y^*\) belongs to none.
Since the classes are nested, this proves failure for every \(\kappa\ge K\).

For \(\kappa<K\) take \(\phi=(1-\delta)\phi_*\). Truncate
\(\delta y^*+(1-\delta)d^*\) after the first \(N\) samples.
Causality gives precisely the first \(N\) samples of \(y^*\) as output
on that interval. For finite \(s\), their norm \(Y_N\) tends to infinity, so
\[
 \Gamma_s(G,\kappa)\ge
 \frac{Y_N}{\delta Y_N+(1-\delta)\norm{d^*}_s}
 \longrightarrow 1/\delta .
\]
Together with Proposition~\ref{prop:open} and \eqref{eq:general}, this
proves Theorem~\ref{thm:main}.

\begin{corollary}[Two inputs and a possible offset]\label{cor:two}
For each \(G\in\calG\), consider the loop
\[
 e_1=a+\phi(e_2),\qquad e_2=b+Ge_1 .
\]
Let \(\Pi_N\) retain the first \(N\) samples and use the Euclidean norm
on pairs of prefixes. The slopes for which
\begin{equation}\label{eq:offset}
 \exists C<\infty\ \ \forall\phi\in\calF_\kappa\
 \ \exists\beta_\phi<\infty\ \ \forall a,b,N:\quad
 \norm{\Pi_N(e_1,e_2)}_2\le C\norm{\Pi_N(a,b)}_2+\beta_\phi
\end{equation}
are exactly \(0\le\kappa<K\). In particular, the margin in
\eqref{eq:interval} is \(73/34\).
\end{corollary}
\begin{proof}
Strict causality gives totality and uniqueness. Below \(K\), the signal
\(e_2\) satisfies \eqref{eq:loop} with \(d=b+Ga\). Truncate both inputs
to their first \(N\) terms, preserving these output prefixes. Theorem
\ref{thm:main} bounds \(\norm{\Pi_N e_2}_2\) by
\(\Gamma_2(G,\kappa)(\norm{\Pi_N b}_2+\wt G\norm{\Pi_N a}_2)\).
Use \(|e_1|\le |a|+\kappa|e_2|\) pointwise, so that \(\beta_\phi=0\)
suffices. At or above \(K\), choose the single fixed function \(\phi_*\),
\(a=0\) and \(b=d^*\). The right side of \eqref{eq:offset} stays bounded
as \(N\) increases, while \(\norm{\Pi_N e_2}_2\to\infty\).
Thus even a function-dependent offset cannot restore the bound.
\end{proof}

\subsection{A lower bound on the asymptotic gain}
The blow-up order in \eqref{eq:gains} is exact. One can improve the
lower constant by modifying two phases of the target output.
For \(\kappa<K\) sufficiently close to \(K\), put
\[
 h=\tfrac12(1/\kappa-1/K)=\delta/(2\kappa),\qquad
 0<h<y_1^*,\qquad \widetilde y=y^*+(h,-h,0)_{\rm per}.
\]
Here the subscript denotes periodic repetition. The nonlinearity
\(\kappa(s-y^*_1+h)_+\) maps \(\widetilde y\) to \(u^*\), because
\(\kappa(\gamma\tau+2h)=1\). Truncate \(d^*+(h,-h,0)_{\rm per}\)
at \(3N\) samples. Its norm differs from \(\sqrt{2N}\,h\) by at most
\(\norm{d^*}_2\). Write \(|\,\cdot\,|_{2,3}\) for the Euclidean norm of
one period. Taking \(N\to\infty\) first yields
\begin{equation}\label{eq:asym}
 \Gamma_2(G,\kappa)\ge\frac{|\widetilde y|_{2,3}}{\sqrt2\,h},
 \qquad
 \liminf_{\kappa\uparrow K}\delta\,\Gamma_2(G,\kappa)
       \ge\sqrt2\,K |y^*|_{2,3}.
\end{equation}
At the benchmark the latter lower bound equals
\(\sqrt{2(1980^2+722^2+1461^2)}/1258\approx2.88285\).
We do not know if it is sharp.

\section{Peak gain and dynamics at the critical slope}\label{sec:peak}
Put \(\kappa=K\). For the rest of this section it is essential that a
single \(\phi\) govern the whole trajectory. Define
\[
 W_t=\max_{0\le j\le6} Z_{t-j}.
\]
Applying Lemma~\ref{lem:win} to the window ending at \(t\) gives
\begin{equation}\label{eq:W}
 |v_{t+1}|\le Z_{t+1}\le W_t+\tfrac{11}5 e_t,\qquad
 W_{t+1}\le W_t+\tfrac{11}5 e_t .
\end{equation}
This argument also applies to histories ending at a prescribed time.
To bound \(v_{t+1}\), the feedback equation is needed only through time
\(t\), since \(X\) is causal and \(P\) advances by just one step.

\subsection{Rigidity of a peak}
\begin{lemma}\label{lem:rigid}
Fix the plant parameters in \(\calG\) and \(\phi\in\calF_K\).
Suppose a bounded history \((v_t)_{t\le0}\) satisfies
\begin{equation}\label{eq:past}
 (Pv)_t=\gamma\phi((Xv)_t)\quad(t<0),\qquad
 \sup_{t\le0}|v_t|=|v_0|=A>0 .
\end{equation}
Then the history extends to a three-periodic solution whose input and
output are a common nonzero real multiple of \((u^*,y^*)\), up to shift.
For the given \(\phi\) there is at most one such orbit up to shift, and
at most one possible \(A>0\).
\end{lemma}
\begin{proof}
By simultaneous reflection of \(v\) and \(\phi\) we can assume \(v_0=A\).
Write \(p_t=(Pv)_t\) and \(y_t=(Xv)_t\) for \(t<0\).
Relabel time zero as sample 7. Then \(M\le A\) and
\eqref{eq:windowbound} gives \(A\le M\). By \eqref{eq:equal}, three
steps earlier the value was also \(A\). Repeating backwards, in the
original indexing we get
\[
 v_i=A,\quad p_i>0,\quad p_{i+1}=p_{i+2}=0
 \qquad (i=-3,-6,-9,\ldots).
\]
Let \(\Delta_t=v_t-v_{t-3}\) and \(D_{\Delta}=\sup_{t\le0}|\Delta_t|\). For each such
\(i\), \(\Delta_i=\Delta_{i+3}=0\). Subtract \(p=Pv\) three steps apart at
\(i+2\) and then at \(i+1\). Since \(|(H\Delta)_t|\le0.75D_{\Delta}\), this gives
\[
 |\Delta_{i+2}|\le\frac{0.75D_{\Delta}}{1+\tau}\le0.477D_{\Delta},\qquad
 |\Delta_{i+1}|\le\frac{(0.477+0.75)D_{\Delta}}{1+\tau}\le0.78D_{\Delta} .
\]
These inequalities cover the remaining indices, hence \(D_{\Delta}=0\).
Periodic extension preserves the equations, as every index can be
shifted back into the past by a multiple of three. On bounded bilateral
signals \(P^{-1}P=I\) by absolute convergence. Thus \(u=Uu^*\) and
\(y=Uy^*\) for some \(U>0\) in the reflected coordinates.

Return to the original \(\phi\) and put
\(h_\pm=\sup\{s\ge0:\phi(\pm s)=0\}\), allowing infinity.
For a positive pulse \(U\), the slope bound is attained between
\(Uy^*_1\) and \(Uy^*_0\). Adding the two slope inequalities at any
intermediate point shows that \(\phi\) is affine with slope \(K\)
throughout the interval. Monotonicity and \eqref{eq:shape} now imply
\begin{equation}\label{eq:dead}
 0<h_+=Uy^*_1<\infty,\qquad
 h_-\ge -Uy^*_2=(P(1)-1)h_+ .
\end{equation}
A negative pulse interchanges \(h_+\) and \(h_-\) and replaces \(U\)
by its magnitude. Since \(P(1)>2\), the two orientations cannot coexist,
and the nonzero amplitude is uniquely determined in either orientation.
The filter \(v=\gamma P^{-1}u\) then fixes \(A\).
\end{proof}

Every nonzero periodic solution, of any period, has a nonzero \(v\)
since \(p=Pv\) and \(x=Xv\). Shifting a maximum of \(|v|\) to the
origin and applying Lemma~\ref{lem:rigid} classifies all such solutions.
The past determines the future uniquely by
\[
 v_{t+1}=\gamma\phi((Xv)_t)-(1+\tau)v_t-(Hv)_t .
\]
The three distinct values in \eqref{eq:shape} ensure least period three.

\subsection{A uniform peak-gain bound}
We prove
\begin{equation}\label{eq:uniform}
 C_*:=\sup_{G\in\calG}\Gamma_\infty(G,K(G))<\infty .
\end{equation}
Suppose otherwise. Choose plants, functions, bounded disturbances and
finite prefixes for which the peak output divided by the disturbance
norm tends to infinity. As \(y=Xv+d\) and \(\wt X<3.1\), the corresponding
prefix maxima \(A_n=\max|v^{(n)}_t|\) may be taken positive with
\(\norm{d^{(n)}}_\infty/A_n\to0\).
For \(V^{(n)}=v^{(n)}/A_n\) set
\[
 f_n(s)=\gamma_n\phi_n(A_ns)/A_n,\qquad
 P_n V^{(n)}=f_n\big(X_n V^{(n)}+d^{(n)}/A_n\big).
\]
The functions vanish at zero and have slopes in \([0,1/\tau_n]\),
uniformly bounded even when \(\gamma_n\) is unbounded.

Pass to a subsequence on which \(\tau_n\to\tau\), all coefficients of
\(H_n\) converge, and \(f_n\to f\) locally uniformly. This is possible
by diagonal extraction and the Arzel\`a--Ascoli theorem on compact
intervals. Fatou's lemma gives \(\wt{H-H_0}\le\eps\) for the coefficient
limit \(H\). Moreover,
\(\sum_{j>J}|[H_n]_j|\le(3/4)\lambda^{J+1}\), so the convergence is in
ordinary \(\ell^1\), also for \(zH_n\). Thus the limiting parameters
with \(\gamma=1\) are admissible and \(f\in\calF_{1/\tau}\).

For \(a=1/2\) and \(a=1\), shift the first index with
\(|V^{(n)}_t|\ge a\) to time zero. Both indices lie in the selected
prefix. With the zero prehistory included, both shifted histories are
bounded by one through time zero. Pass to a further common subsequence
giving pointwise limits on all nonpositive indices. The uniform tail
bound just proved permits passage through the convolutions at each
\(t<0\), including \(t=-1\). The two limits satisfy the same equation
in \eqref{eq:past} with \(\gamma=1,\ \phi=f\). In each case
\(|v_t|\le a\) for \(t<0\) and \(|v_0|\ge a\). Equation~\eqref{eq:W}
gives \(|v_0|\le a\). These two different peak heights for the same
function and plant contradict Lemma~\ref{lem:rigid}, proving
\eqref{eq:uniform}.

For \(\kappa'\ge K\) and \(\phi\in\calF_{\kappa'}\), set
\(\psi=(K/\kappa')\phi\). The same output is obtained with \(\psi\)
and disturbance \(d'=d+(1-K/\kappa')Gu\), where \(u=\phi(y)\).
Truncating \(d'\) after each prefix before applying \eqref{eq:uniform}
avoids any assumption of boundedness of the original output. It gives
\[
 \norm{\Pi_N y}_\infty\le C_*\big(\norm d_\infty+
          (\kappa'-K)\wt G\norm{\Pi_N y}_\infty\big).
\]
By \eqref{eq:bounds}, \(B_*:=\sup_{\calG}K(G)\wt G<\infty\) since
\(K\wt G\le\wt X\wt{P^{-1}}/\tau\). Taking
\(\eta=1/(2C_*B_*)\) gives peak gain at most \(2C_*\) for
\(K\le\kappa'\le(1+\eta)K\).
For the upper bound in \eqref{eq:peak}, prescribe \(y_t=t\) and take
\(\phi(s)=s/G(1)\). Then
\[
 d_t=y_t-(Gu)_t=\frac{1}{G(1)}
       \sum_{j\ge1} g_j\min(j,t)
\]
has \(d_1=1\) and is bounded since \(\sum j|g_j|<\infty\), while \(y\) is unbounded.

\subsection{Convergence for vanishing disturbances}
Fix \(G,\phi\) at the critical slope and let \(d_t\to0\).
By \eqref{eq:uniform}, \(y,u,v\) are bounded. Along any sequence of
shifts tending to infinity we may take a subsequence converging
pointwise on \(\Z\) to a bilateral unforced solution for this same
\(\phi\). Indeed the signals are bounded, the filters have summable
tails, and \(\phi\) is continuous. The shifted \(Z,W\) converge to
their counterparts on that solution because the terms with \(j>J\)
in the supremum defining \(Z\) are bounded by
\(\lambda^{J+1}\norm v_\infty\).

We claim that \(W_t\) converges. Otherwise choose
\(\liminf W_t<b<a<\limsup W_t\). After arbitrarily late times \(s\)
with \(W_s<b\), take the first \(t>s\) with \(W_t\ge a\). By
\eqref{eq:W}, \(W_t-a\to0\) and \(t-s\to\infty\) as \(s\to\infty\),
since each upward increment is at most \((11/5)\sup_{j\ge s}e_j\to0\).
All retained terms from \(W_{t-1}\) are below \(a\), as is
\(\lambda Z_{t-1}\). Hence \(W_t=|v_t|\). A translation limit at
these \(t\)'s has past bounded by \(a\) and \(|v_0|=a\).
Doing this for two different intermediate levels contradicts
Lemma~\ref{lem:rigid}.

Write \(w=\lim W_t\). If \(w=0\), then \(|y_t|\le\wt X Z_t+|d_t|\to0\).
If \(w>0\), every translation limit has \(W_t=w\) for all \(t\).
In each seven-sample window some \(Z_i=w\), hence \(|v_i|=w\) since
\(\lambda Z_{i-1}<w\). The lemma and forward uniqueness show that
all limits are shifts of the same nonzero orbit. The distance of \(y_t\)
to its three distinct output values consequently tends to zero.
Eventually the nearest value is unique and its phase advances by one
modulo three at each step. Otherwise a subsequence of violating pairs
would have a translation limit violating that order on the orbit.
This proves Theorem~\ref{thm:peak}. For the stable realization of
\(\Gb\), the free response of any fixed finite initial state can be
included in the vanishing disturbance.

\newpage
\section{The exact peak margin and the gain near it}\label{sec:sharp}
A first crossing of a large level by an internal coordinate can occur
only in two ways. In one case, two consecutive outputs have the sign
of the crossing. In the other, the feedback must be small on a whole
interval around zero. We exclude the second case by examining the
first crossing of one sixth of the level. For the first case we use
a recursion adapted to the constant response. This section proves
Theorem~\ref{thm:sharp} directly, without using the compactness argument
in Section~\ref{sec:peak}.

\subsection{Coordinates adapted to the constant response}
Keep the reference filters \(P_0,X_0\) of Section~\ref{sec:plants},
write \(m=m_0,\ n=n_0,\ \tau=\tau_0\) and put
\[
 \beta=\frac{\gamma_0}{\Gb(1)}=\frac{2183}{1241},\quad
 a=\frac{101}{170},\quad b=\frac{69}{170},\quad
 l=\frac54,\quad T=\frac{4n}{5}.
\]
In particular \(a+b=1,\ \beta\tau=74/73\). We have
\begin{equation}\label{eq:DCfact}
 (1+m z^{-1})(P_0-\beta X_0)=z-a-bz^{-1}
                         =(z-1)(1+bz^{-1}).
\end{equation}
Consider the following class, with a real causal \(F\), possibly with
feedthrough, and arbitrary \(\gamma>0\).
\begin{equation}\label{eq:newplants}
 X=X_0+F,\qquad P=P_0+\beta F,\qquad
 G=\gamma X P^{-1},\qquad \wt F\le \xi:=10^{-4}.
\end{equation}
These are new coordinates, local to this section. They preserve
\(P-\beta X=P_0-\beta X_0\) exactly. The benchmark corresponds to
\(F=0,\gamma=\gamma_0\). The inverse of \(P\) is strictly causal and
stable in \(\calA\), since \(\beta\xi\wt{P_0^{-1}}<1\) by
Lemma~\ref{lem:bounds}. Also
\begin{equation}\label{eq:S}
 S=X(1)=c+T/(1+m)+F(1)\in(1.718,1.72),\qquad G(1)=\gamma/\beta .
\end{equation}

\begin{lemma}\label{lem:newopen}
The class \eqref{eq:newplants} contains a neighborhood of \(\Gb\)
in the strictly causal subspace of \(\calA\).
\end{lemma}
\begin{proof}
For \(G\) near \(\Gb\) choose \(\gamma=\beta G(1)>0\), put \(w=z^{-1}\)
and define
\[
 R_G=\frac{(1+mw)(1-G/G(1))}{(1-w)(1+bw)} .
\]
Division by \(1-w\) is continuous on its zero subspace by the estimate
in Proposition~\ref{prop:open}, and \(b<\lambda\). Thus \(R_G\) is
continuous in \(G\) and has constant coefficient one. At the benchmark
\(R_{\Gb}=z/P_0\) by \eqref{eq:DCfact}, with inverse \(wP_0\in\calA\).
Locally \(P=zR_G^{-1}\) gives \(P-P_0\) causal and small in \(\calA\)
because the constant terms of the inverses agree. Set \(F=(P-P_0)/\beta\).
Then \(P(1-G/G(1))=P_0-\beta X_0\) as a filter identity by construction,
so \(G=\gamma(X_0+F)P^{-1}\). Continuity gives \(\wt F\le\xi\)
in a neighborhood.
\end{proof}

Take \(0\le\kappa\le1/G(1)\) and set \(\Delta=1-\kappa G(1)\). Write
\[
 v=P^{-1}p,\qquad p=\gamma u,\qquad q=\beta y-p,\qquad
 f=Fv,\qquad x^0=X_0v,\qquad p^0=P_0v .
\]
In particular \(x=x^0+f,\ p=p^0+\beta f\).
The functions \(y\mapsto p\) and \(y\mapsto q\) are nondecreasing,
since \(p\) has slopes between 0 and \(\beta(1-\Delta)\).
At \(y_i\ge0\) we have \(q_i\ge\beta\Delta y_i\). By \eqref{eq:DCfact},
\begin{equation}\label{eq:DCrec}
 v_{i+1}=a v_i+b v_{i-1}-q_i-mq_{i-1}+\beta(d_i+m d_{i-1}).
\end{equation}
The reference equations also give
\begin{equation}\label{eq:peakstate}
 \begin{aligned}
 x_i^0&=cv_i+r_i,\qquad r_{i+1}=T v_i-mr_i,\\
 v_{i+1}&=v_i/8-l x_i^0+p_i^0
        =-(1+\tau)v_i-l r_i+p_i^0\\
        &=v_i/8+(\beta-l)x_i^0-q_i+\beta d_i .
 \end{aligned}
\end{equation}
If \(|v_j|\le1\) for \(j\le i\), then
\(|r_i|\le T/(1-m)<0.6\) and \(|f_i|\le\xi\).

\subsection{The alternatives at a first crossing}
\begin{lemma}\label{lem:cross}
Use the last seven samples before a positive crossing, relabelled
\(0,\ldots,6\). Suppose \(|v_i|\le1\) for \(i\le6,\ v_7>1\)
and \(\norm d_\infty\le0.006\). Then \(|y_i|<2\) on these samples,
and one of the following holds.
\begin{enumerate}
\item[\rm (i)] \(y_5,y_6\ge0\) and \(p_6>1/2\).
\item[\rm (ii)] \(y_4>y_5>0.34,\quad y_6<-0.69,\quad
       p_4>1/2,\quad 0\le p_5-p_6<0.04\).
\end{enumerate}
\end{lemma}
\begin{proof}
The output bound is \(c+0.6+\xi+0.006<2\).
If \(y_5,y_6\ge0\), then \(x_6^0\ge-0.006-\xi\).
By \eqref{eq:peakstate},
\(p_6>1-1/8-l(0.006+\xi)-\beta\xi>1/2\).

Otherwise take the first true row of Table~\ref{tab:rows}, using
the present \(p,q\). We give the recalculation because the slope in
\(q\) has changed. Put \(q^0=\beta x^0-p^0\). For the reference signals,
\[
 q^0=\tfrac{74}{73}(x^0/\tau-p^0)+p^0/73 .
\]
Consequently in \eqref{eq:back} replace \(A_i,B_i\) by
\(A_i+B_i/73,74B_i/73\), respectively, leaving \(T_i=A_i-B_i\)
unchanged. The resulting ceilings in \eqref{eq:check} are
\[
 \begin{array}{c|rrrrrrrrrr}
 \text{row}&2&3&4&5&6&7&8&9&10&11\\ \hline
 \text{ceiling}&980&789&877&911&919&870&981&954&958&923 .
 \end{array}
\]
Here \(|(H_0v)_0|\le3/4\) as before. The perturbations of the actual
signals are \(p-p^0=\beta f,\ q-q^0=\beta d\).
For the original row weights \(\sum|A_i|/D\le6,\ \sum|B_i|/D\le1\)
in rows 2--11. Thus if \(L(p,q)\le0\) we obtain
\[
 v_7\le0.981+6\beta\xi+0.006\beta<1 .
\]
By the order argument in Section~\ref{sec:certificate}, only rows
5 and 6 with \(P_{45}>0\) remain. In particular
\(y_4>y_5>0>y_6\).

Write \(g=y_4-y_5\). The reference three-step identity gives
\begin{align*}
 v_7
 &=v_4+p_6-p_5+\tau(p_4-p_5)-g+\mathcal R,\\
 \mathcal R
 &=d_4-d_5-\beta(f_6-f_5)+(1-\tau\beta)(f_4-f_5).
\end{align*}
Using \(\tau(p_4-p_5)\le(74/73)g\), \(g<2\), and \(p_5\ge0\ge p_6\),
we conclude
\begin{equation}\label{eq:loss}
 (1-v_4)+p_5-p_6
 < 2/73+0.012+2\xi(\beta+1/73)<0.04 .
\end{equation}
In particular \(v_4>0.96\). Also \(p_6^0\le\beta\xi\), so
\(y_6<-(1-1/8-\beta\xi)/l+\xi+0.006<-0.69\).

It remains to bound \(y_5,p_4\) from below. Set \(A=1+\tau\),
\(J=A^2-n=1143/590\), \(L_0=1-(A+1)\beta\xi\).
Two steps of \eqref{eq:peakstate} give
\[
 Jv_5+\tfrac94r_5=v_7+A p_5^0-p_6^0>L_0 .
\]
As \(1-9c/(4J)<0\) and \(r_5\le0.6\), we obtain
\[
 \begin{aligned}
 v_5&>(L_0-9\cdot0.6/4)/J>-0.182,\\
 y_5&>cL_0/J+(1-9c/(4J))0.6-\xi-0.006>0.34,\\
 p_4&=v_5+A v_4+l r_4+\beta f_4
     >-0.182+0.96 A-0.6l-\beta\xi>1/2 .
 \end{aligned}
\]
This proves (ii).
\end{proof}

\begin{corollary}\label{cor:scale}
Suppose \(\norm d_\infty\le0.001\). At the first \(t\) with
\(|v_t|>1\), if any, reflect all signals and the nonlinearity if needed
so \(v_t>1\). Then \(y_{t-1},y_{t-2}\ge0\).
\end{corollary}
\begin{proof}
Assume alternative (ii) of Lemma~\ref{lem:cross} at \(t\).
The static nondecreasing function \(p(s)=\gamma\phi(s)\)
must satisfy
\[
 |p(s)|<0.04\qquad (|s|\le0.34)
\]
by interpolation between the two samples with \(y_6<-0.69\) and
\(y_5>0.34\). Now take the first \(j\le t\) with \(|v_j|>1/6\).
Multiply all signals by \(6\operatorname{sign}(v_j)\) and transform
the nonlinearity by \(\phi(s)\mapsto h\phi(s/h)\), with
\(h=6\operatorname{sign}(v_j)\). The slopes are preserved and the
new disturbance norm is at most \(0.006\).
Either alternative of the lemma yields, in the original units,
a sample satisfying
\[
 |y_i|<2/6<0.34,\qquad |p_i|>1/12>0.04 .
\]
This is impossible for the same function. The argument also permits
\(j=t\) and overlapping windows.
\end{proof}

\subsection{An invariant bound with the sharp constant}
Suppose \(0<\Delta\le1/2000\). By simultaneous scaling of signals and
the static function as above, normalize the nonzero disturbance to
\begin{equation}\label{eq:Dnorm}
 D_*=\norm d_\infty=\frac{\Delta S}{1-\Delta}<0.001 .
\end{equation}
We shall show \(|v_i|\le1,\ |x_i|\le S\) for all \(i\).
All arguments up to a possible first violation concern finite prefixes.

For the positive bound use the deficits
\[
 U_i=1-v_i,\quad B_i=U_i+bU_{i-1},\qquad
 Z_i^+=\sup_{j\ge0}\lambda^j U_{i-j} .
\]
In the negative prehistory \(U_i=1\), so \((XU)_i=S-x_i\) for all
times, by convolution on the full history. We retain the constant
prehistory of \(U\) in every filter applied to it.

\begin{lemma}\label{lem:deficit}
On every prefix where \(|v_i|\le1\) we have \(Z_i^+\le200 B_i\).
If the prefix ends at \(i-1\) and \(y_{i-1},y_{i-2}\ge0\), then
\(U_i\ge0\) even without assuming a bound on \(v_i\).
\end{lemma}
\begin{proof}
Proceed by induction from the negative prehistory. When both
\(y_{i-1},y_{i-2}\ge0\), use \(q_j\ge\beta\Delta y_j\)
in \eqref{eq:DCrec}. The constant terms cancel by
\((1-\Delta)D_*=\Delta S\), giving
\begin{equation}\label{eq:defrec}
 U_i\ge aU_{i-1}+bU_{i-2}
       -\beta\Delta\big((XU)_{i-1}+m(XU)_{i-2}\big).
\end{equation}
Since \((1+mz^{-1})X_0=c+(T+mc)z^{-1}\), the absolute value of
the last term is at most
\[
 \frac{\beta}{2000}
 \left[\max\{c,(T+mc)/b\}+200\xi(1+m/\lambda)\right] B_{i-1}
 \le0.01 B_{i-1}.
\]
Here we used \(|(FU)_k|\le\xi Z_k^+\) on the preceding history
and \(Z_{i-2}^+\le Z_{i-1}^+/\lambda\).
Thus \(U_i\ge(a-0.01)U_{i-1}+0.99bU_{i-2}\ge0\).
Also \(B_i\ge0.99 B_{i-1}\), whence
\(Z_i^+=\max\{U_i,\lambda Z_{i-1}^+\}\le200 B_i\).
No bound on \(v_i\) was used in this case.

For the other cases assume \(|v_i|\le1\) as part of the prefix.
A negative sample \(y_j<0\) implies
\(v_j<(0.6+\xi+0.001)/c<0.442\), hence
\(r_{j+1}<0.442T+0.6m<0.329\).
If \(y_{i-1}<0\), then \(B_i\ge b U_{i-1}>0.01\).
If \(y_{i-2}<0\le y_{i-1}\), then \(q_{i-1}\ge0\) and
\eqref{eq:peakstate} gives
\[
 v_i\le1/8+(\beta-l)(c+0.329)+0.001\beta<0.99 .
\]
Again \(B_i>0.01\). In either case \(Z_i^+\le2\le200 B_i\),
which completes the induction.
\end{proof}

If \(|v_i|>1\) for the first time, reflect so \(v_i>1\).
Corollary~\ref{cor:scale} gives the two nonnegative samples required
by Lemma~\ref{lem:deficit}, which then gives \(v_i\le1\). This proves
the asserted bound on \(v\).

We next transfer it to \(x\) with the constant \(S=X(1)\).
If \(y_{i-1}<0\), the estimate on \(r_i\) in the lemma gives
\(x_i<c+0.329+\xi<S\). If \(y_{i-1}\ge0\), let
\(h=\beta(1-\Delta)-l>0.5\). From \eqref{eq:peakstate},
\(q_{i-1}\ge\beta\Delta y_{i-1}\) and \eqref{eq:Dnorm} we get
\begin{equation}\label{eq:outdef}
 U_i\ge U_{i-1}/8+h(X_0U)_{i-1}
                    -\beta\Delta(FU)_{i-1}.
\end{equation}
The cancellation here uses \(1/8+(\beta-l)X_0(1)=1\).
Write \(R=(X_0-c)U\), so \(R_i=T U_{i-1}-mR_{i-1}\).
Substituting the upper bound for \(R_{i-1}\) from
\eqref{eq:outdef} gives
\begin{align*}
 S-x_i=(XU)_i
 &\ge(c-m/h)U_i+\big(T+mc+m/(8h)\big)U_{i-1}\\
 &\hspace{1em}+(FU)_i-(m\beta\Delta/h)(FU)_{i-1}.
\end{align*}
The first line is at least \(0.9B_i\). The absolute value of the
second line is bounded by
\(200\xi(1+m\beta\Delta/(\lambda h))B_i<0.021 B_i\)
when \(B_i>0\), and vanishes when \(B_i=0\). Thus \(x_i\le S\).
Reflection supplies \(x_i\ge-S\) as well. By \eqref{eq:Dnorm},
\[
 \norm y_\infty\le S+D_* = D_*/\Delta .
\]
Nesting the slope classes gives the upper bound 2000 for
\(\Delta\ge1/2000\).

\subsection{A matching lower bound and the endpoint}
For \(\phi(s)=\kappa s\), prescribe
\(y_t=\min\{t,N\}\) for \(t\ge0\), zero for \(t<0\).
The required disturbance is
\[
 d_t=\Delta y_t+\kappa\sum_{j\ge1}g_j(y_t-y_{t-j}),\qquad
 \norm d_\infty\le\Delta N+\kappa\sum_{j\ge1}j|g_j|.
\]
The last sum is finite, and \(d_1=1\). Letting \(N\to\infty\) gives the lower bound
in \eqref{eq:sharp}. At the endpoint use the untruncated ramp \(y_t=t\)
and \(\kappa=1/G(1)\). Then \(d\) stays bounded and \(y\) is unbounded.
The same linear law is admissible above the endpoint. This proves
Theorem~\ref{thm:sharp}.

\section{Global and local interpolation}\label{sec:local}
The window estimate uses only comparisons between samples at most six
steps apart and comparisons with the origin. We give two consequences,
one for finite-horizon optimization and one for peak gain.

\subsection{A finite-horizon formulation}
Let \(G_N\) be the zero-state map on \(N\) samples. For
\(y,u\in\R^N\), append \(y_\star=u_\star=0\) and define
\(\mathcal S_N(\kappa)\) by
\begin{equation}\label{eq:interp}
 (u_i-u_j)^2\le\kappa(u_i-u_j)(y_i-y_j)
 \quad(i,j\in\{\star,0,\ldots,N-1\}).
\end{equation}
These conditions are necessary and sufficient for interpolation by a
common member of \(\calF_\kappa\). Indeed equal abscissas force equal
ordinates. After merging duplicates, linear interpolation between
successive points in increasing order of \(y\) and constant extension
at both ends give such a function.

The normalized minimum residual satisfies
\begin{equation}\label{eq:residual}
 \mathcal E_G(\kappa):=\inf_{N\ge1}\
 \inf_{\substack{(y,u)\in\mathcal S_N(\kappa)\\ \norm y_2=1}}
 \norm{y-G_Nu}_2
 =1/\Gamma_2(G,\kappa),
\end{equation}
with \(1/\infty=0\). To see one inequality, extend the residual by zero
and use the interpolant. A zero residual would force a zero prefix by
strict causality, contradicting the normalization. The resulting output has norm at least one
on the given prefix, so \(\mathcal E_G\ge1/\Gamma_2\).
Conversely, homogeneity of \eqref{eq:interp} on each prefix of a true
trajectory yields
\(\mathcal E_G\norm{\Pi_N y}_2\le\norm{\Pi_N d}_2\). Passing to the
limit when \(\mathcal E_G>0\) gives the reverse inequality, which is
automatic for \(\mathcal E_G=0\). In particular, at the benchmark
\(\delta/2000\le\mathcal E_{\Gb}(\kappa)\le\delta\) below \(\Kb\).

\subsection{A separation for every fixed window length}
For an integer \(L\ge7\), consider triples \((y,u,d)\) satisfying
\(y=Gu+d\) and \eqref{eq:interp} within every window of \(L\) consecutive
samples, always including the origin. Overlapping samples have the
same values. Different windows may have different interpolants.
Define the gain by the supremum of \(\norm y_s/\norm d_s\) over these
triples with \(0\ne d\in\ell^s\), and the margin as in \eqref{eq:def}.
This trajectory formulation requires no choice of a time-varying law.

\begin{proposition}\label{prop:local}
For every \(G\in\calG\) and fixed finite \(L\ge7\) the window margins
equal \(K(G)\) for all \(1\le s\le\infty\). All the corresponding gains
are infinite at equality.
\end{proposition}
\begin{proof}
The zero extension to negative times preserves the needed comparisons
because every window includes the origin. Thus Lemma~\ref{lem:win} and
\eqref{eq:general} apply below \(K\). For finite exponents the static
example \eqref{eq:tail} remains feasible at \(K\).

For the peak gain, use the bilateral unit-pulse train \(u^*\) and its
response \(y^*\) from Section~\ref{sec:gain}. Prescribe for \(t\ge0\)
\begin{equation}\label{eq:ramp}
 u_t=t u_t^*,\qquad y_t=t y_t^*+L y_1^* u_t^*,\qquad d=y-Gu .
\end{equation}
Call a time \(t\) a pulse time when \(u_t^*=1\). Two pulse times have
secant slope \(1/y_0^*<K\), and two nonpulse times have equal input
values. For a pulse time \(t\) and a nonpulse time \(j\) in the same
window, \(y_j\le(t+L)y_1^*\). The same bound holds for the origin.
Hence
\[
 y_t-y_j\ge t(y_0^*-y_1^*)=t/K,\qquad u_t-u_j=t .
\]
This proves all the required inequalities, including \(t=0\).
Finally, substituting the bilateral convolution for \(y_t^*\) yields
\[
 d_t=L y_1^* u_t^*+\sum_{j\ge1}g_j\min(t,j)\,u^*_{t-j},\qquad
 |d_t|\le L y_1^*+\sum_{j\ge1}j|g_j|.
\]
Thus \(d\) is bounded and \(d_0=L y_1^*>0\), while the pulse outputs
grow without bound. Nesting completes the proof.
\end{proof}

For any fixed positive pulse time, a later nonpulse time in phase 1
eventually has a larger output and zero input. This violates global
monotonicity. The example explains precisely which comparisons are
lost in passing from Theorem~\ref{thm:peak} to Proposition~\ref{prop:local}.

\section{Odd nonlinearities}\label{sec:odd}
Let \(\ko(G)\) denote the odd-class margin in \eqref{eq:def} for \(s=2\).
At \(\Gb\) the multiplier below belongs to the family in \cite[Lemma~22]{CIexact}.

\begin{theorem}\label{thm:odd}
In a possibly smaller open neighborhood of \(\Gb\) in the strictly
causal subspace of \(\calA\),
\[
 \ko(G)=\Ko(G):=1/G(1),\qquad \ko(\Gb)=37/17 .
\]
The odd-class gain is infinite at this endpoint.
\end{theorem}
\begin{proof}
Use the causal multiplier \(M(z)=1+(4/5)z^{-1}\).
For \(z=e^{\ii\omega},\ t=\cos\omega\), direct expansion gives
\begin{equation}\label{eq:odd}
 \Re\big[M(1-\tfrac{37}{17}\Gb)\big]=
 \frac{(1-t)(11040t^2+20656t+9717)}{85|10z^2+18z+9|^2}.
\end{equation}
For instance, multiply the left side by the squared denominator
modulus and use \(\cos(2\omega)=2t^2-1\) and
\(\cos(3\omega)=4t^3-3t\). The quadratic has discriminant
\(-2432384\) and positive leading coefficient.

For \(G\) near \(\Gb\), \(G(1)>0\). Set
\(f_G(\omega)=\Re[M(1-\Ko(G)G)]\) on the unit circle.
The map \(G\mapsto f_G\) is continuous in \(C^2[-\pi,\pi]\) because
\(\sup_{j\ge0}(1+j^2)\lambda^j<\infty\). Each \(f_G\) is even with
\(f_G(0)=f'_G(0)=0\). Taylor's formula and
\(1-\cos\omega\ge2\omega^2/\pi^2\) on this interval give
\[
 \left\|\frac{f_G-f_{\Gb}}{1-\cos\omega}\right\|_\infty
 \le\frac{\pi^2}{4}\norm{f_G''-f_{\Gb}''}_\infty
\]
with the quotient extended continuously at zero. By \eqref{eq:odd},
\(f_{\Gb}/(1-\cos\omega)\) has a strictly positive minimum there and
on the rest of the interval. Thus \(f_G\ge0\) in a neighborhood.
Writing \(\delta_{\rm o}=1-\kappa/\Ko(G)>0\), we obtain
\[
 \Re[M(1-\kappa G)]
 =\delta_{\rm o}\Re M+(1-\delta_{\rm o})f_G
 \ge\delta_{\rm o}/5 .
\]

It remains to check the time-domain inequality on actual finite
prefixes. Write \(b_t=\kappa y_t-u_t\) and use a superscript \(N\)
for truncation to the first \(N\) samples followed by zero extension.
Oddness and \eqref{eq:secant} imply that \(|u^N|\) and \(|b^N|\) are
nondecreasing functions of \(|y^N|\), with \(u^N_tb^N_t\ge0\).
Append one zero to the prefix and cyclically shift the \(b\)-entries
by one place. The rearrangement inequality gives
\[
 \sum_t|u_t^N b_{t-1}^N|\le\sum_t u_t^N b_t^N,\qquad
 \langle u^N,M b^N\rangle\ge0.
\]
The extra zero implements the initial boundary. On the support of
\(u^N\), causality gives
\(M b^N=M(\kappa d^N-(1-\kappa G)u^N)\).
Parseval's identity and \(\sup_{|z|=1}|M(z)|\le9/5\) now yield
\[
 \tfrac{\delta_{\rm o}}5\norm{u^N}_2^2
 \le\langle u^N,M(1-\kappa G)u^N\rangle
 \le\kappa\langle u^N,M d^N\rangle
 \le\tfrac{9\kappa}5\norm{u^N}_2\norm{d^N}_2 .
\]
Letting \(N\to\infty\) bounds \(\norm u_2\) by
\(9\kappa\norm d_2/\delta_{\rm o}\), and \(y=Gu+d\) gives finite gain.

At the endpoint take the odd law \(\phi(s)=s/G(1)\) and constant
output \(y_t=1\) for \(t\ge0\). The required disturbance is
\(G(1)^{-1}\sum_{j>t}g_j\), which decays exponentially. This proves
failure at and above \(\Ko(G)\).
\end{proof}

\section{An explicit parameter interval}\label{sec:curve}
Vary the coefficient of \(z\) in the benchmark denominator. Put
\[
 G_\theta(z)=\frac{11z+6}{10z^2+(18+\theta)z+9},\qquad
 K_3(\theta)=\frac{73+17\theta+\theta^2}{34+5\theta},\qquad
 K_1(\theta)=\frac{37+\theta}{17}.
\]
The subscripts give the periods of the two obstructions. We show that
the period-three bound is sharp up to and including their crossing.

\begin{corollary}\label{cor:curve}
Let \(\theta_c=(\sqrt{5716}-70)/24\approx0.233510\).
For every \(1\le s<\infty\),
\begin{align*}
 \kappa_{*,s}(G_\theta)&=K_3(\theta)
                     &&(-0.003\le\theta\le\theta_c),\\
 \kappa_{*,s}(G_\theta)&\le K_1(\theta)<K_3(\theta)
                     &&(\theta_c<\theta<1).
\end{align*}
Thus \(\theta_c\) is the right endpoint of the largest interval containing
zero on which \(\kappa_{*,s}(G_\theta)=K_3(\theta)\).
\end{corollary}

\begin{proof}
Write \(\theta_-=-0.003,\ \theta_+=0.234,\ \alpha=(18+\theta)/10\).
For \(\theta_-\le\theta<1\) put
\begin{equation}\label{eq:params}
 \begin{aligned}
 \gamma&=\frac{59+6\theta}{73+17\theta+\theta^2},&
 \tau&=\frac{34+5\theta}{59+6\theta},\\
 m&=(8+\theta)/10-\tau,& n&=0.9-(1+\tau)m,\qquad H=n/(z+m).
 \end{aligned}
\end{equation}
The denominator of \(G_\theta\) is Schur stable by the quadratic criterion
\(9<10,\ 37+\theta>0,\ 1-\theta>0\). Direct substitution gives
\(G_\theta(\zeta)=\gamma(\tau-\zeta)\), where \(0<\tau<1\),
\(\gamma>1/2\) and \(K_3=1/(\gamma\tau)\).
For the pulse train in Section~\ref{sec:gain}, \eqref{eq:triple} gives
\(y^*_1=(G_\theta(1)+(1-\tau)\gamma)/3\in(0,\gamma)\), since
\(0<G_\theta(1)<1\). Thus \(w\mapsto K_3(w-y^*_1)_+\) produces the three-cycle.
The linear law with slope \(K_1=1/G_\theta(1)\) sustains the unit output.
In both cases Schur stability gives exponential decay of the tail
disturbance as in \eqref{eq:tail}. Thus the gain is infinite at both
slopes for every finite \(s\). Moreover,
\[
 K_3-K_1=\frac{12\theta^2+70\theta-17}{17(34+5\theta)} .
\]
The numerator changes sign from negative to positive at \(\theta_c\).

It remains to prove stability below \(K_3\) for
\(\theta_-\le\theta\le\theta_c\). On \(I=[\theta_-,\theta_+]\)
we use the following bounds, which we verify below.
\begin{equation}\label{eq:curvebounds}
 0.576<\tau<0.583,\quad 0.223<m<0.242,\quad
 0<n<\tfrac34(\lambda-m),\quad K_3>2 .
\end{equation}
The factors in \eqref{eq:family} satisfy
\[
 (z+m)P=z^2+\alpha z+0.9,\qquad
 \gamma(z+m)X=1.1z+0.6 .
\]
Since \(\alpha^2<3.6\) on \(I\), the two poles of \(P^{-1}\) have modulus
\(\sqrt{0.9}<\lambda\). Hence \(P^{-1}\) is strictly causal in \(\calA\)
and \(\wt H=n/(\lambda-m)<3/4\). We may use
\eqref{eq:variables}--\eqref{eq:step} and \eqref{eq:order} directly.

By nesting it suffices to take \(0<\delta=1-\kappa/K_3\le1/20\).
We retain the tests in Table~\ref{tab:rows} and prove
\begin{equation}\label{eq:curvewin}
 Z_7\le(1-\delta/100)M+\tfrac{11}{5}E .
\end{equation}
In row 1, \(y_5,y_6\ge0\), so \(p_i\le\gamma\kappa y_i\) for \(i=5,6\).
The factor identities give
\[
 v_7+\alpha v_6+0.9v_5=p_6+mp_5
 \le\kappa(1.1v_6+0.6v_5)+\gamma\kappa(d_6+md_5).
\]
Since \(\kappa>1.9\), both \(1.1\kappa-\alpha\) and \(0.6\kappa-0.9\)
are positive. As \(K_1\ge K_3\), their sum is
\(1-1.7(K_1-\kappa)\le1-1.7K_3\delta<1-\delta/100\), even at
\(\theta_c\). Also \(\gamma\kappa(1+m)\le(1+m)/\tau<11/5\).

For rows 2--11 divide the tabulated forms by \(D\), so \(T_6=1\).
In row 10 let \(L_{10}^{(0)}\) denote this normalized form. With
\(t=(\theta-\theta_-)/(\theta_+-\theta_-)\), use
\begin{equation}\label{eq:curveform}
 \begin{aligned}
 L_{10}&=(1-t)L_{10}^{(0)}+tL_{10}^{(1)},\\
 1292L_{10}^{(1)}&=223P_{05}+452P_{61}+668P_{25}+851P_{43}\\
                 &\quad+131P_{4\star}+153P_{\star5}+840P_{6\star}.
 \end{aligned}
\end{equation}
All differences on the right are nonpositive in this branch, including
\(P_{\star5}\) since row 4 failed. The coefficients of \(p_0,\ldots,p_6\)
on the right are \((223,-452,668,-851,982,-1044,1292)\).
Thus \(T_6=1\) and \(L_{10}\le0\).

Use \eqref{eq:back} with the actual \(\tau,m,n\) in place of their
reference values. Since \(\abs{(Hv)_0}\le3M/4\) and \(\sum|B_i|\le1\),
\[
 v_7\le L+WM+E/\tau,\qquad W=\sum_{i=0}^6|C_i|+\tfrac34|J_0|.
\]
We give the exact calculation of uniform bounds on \(W\) over \(I\).
Put \(h=59+6\theta,\ g=34+5\theta\). Then \(hm\) and \(h^2n\) are
polynomials of degrees at most 2 and 3. Each \(A_i\) is affine and
each \(B_i\) constant. Thus \(g(A_i+mB_i/\tau)\) has degree at most 2.
Descending induction in \eqref{eq:back} gives
\(\deg(h^{6-i}gJ_i)\le14-2i\). It follows that \(h^7gJ_0\) and
all \(h^7gC_i\) are polynomials of degree at most 15.

Whenever \(h^7g f\) is a polynomial of degree at most 15, define
\[
 [f]_j=[r^j]\big((1+r)^{15}h^7g f(\theta)\big),\qquad
 \theta=\frac{\theta_-+\theta_+r}{1+r},\qquad 0\le j\le15 .
\]
Here \([r^j]\) extracts the coefficient after substitution.
All \([1]_j\) are positive. The triangle inequality for \(r\ge0\)
and continuity at \(\theta_+\) give
\begin{equation}\label{eq:curvecheck}
 W\le W^+:=\max_{0\le j\le15}
 \frac{\sum_{i=0}^6|[C_i]_j|+\tfrac34|[J_0]_j|}{[1]_j}.
\end{equation}
Substitution in \eqref{eq:back} and \eqref{eq:curvecheck} gives
\[
 \begin{array}{c|rrrrrrrrrr}
 \text{row}&2&3&4&5&6&7&8&9&10&11\\ \hline
 \lceil10^4 W^+\rceil&9970&7811&8601&9110&9115&8739&9929&9547&9994&9835 .
 \end{array}
\]
To reproduce these integers, write \(h^7g f=\sum_{k=0}^{15}c_k\theta^k\).
The binomial theorem gives
\[
 [f]_j=\sum_{k=0}^{15}c_k\!
 \sum_{a=\max(0,j+k-15)}^{\min(j,k)}
 \binom{k}{a}\binom{15-k}{j-a}\theta_-^{\,k-a}\theta_+^{\,a}.
\]
In row 10 the maximum occurs at \(j=15\), with
\(0.99931<W^+<0.99932\). For each inequality in \eqref{eq:curvebounds}, write it as \(f>0\)
by subtraction. The same formula gives \([f]_j>0\) for all \(j\),
proving \eqref{eq:curvebounds} throughout \(I\).

In rows 2--4 and 7--11, \(L\le0\) and
\(W\le0.9994<0.9995\le1-\delta/100\).
In rows 5 and 6 let \(a=\max\{y_4-y_5,0\}\).
If \(a\le M/100\), then \(L\le(1-\delta)a/\tau\) and
\(W+1/(100\tau)\le0.9115+1/(100\cdot0.576)<0.93\).
If \(a>M/100\), the first inequality in \eqref{eq:drop} gives
\(v_7\le M-\delta a+2E\).
Since \(1/\tau<11/5\), reflection and \(\lambda\le1-\delta/100\) now
give \eqref{eq:curvewin}. Applying \eqref{eq:convolution}--\eqref{eq:general}
with \(R=100,\ B=11/5\) gives finite gain for every \(\kappa<K_3\).
\end{proof}

The optimal range of the peak-gain formula in \eqref{eq:sharp} and
the sharpness of the finite-exponent lower bound in \eqref{eq:asym}
remain open.

\clearpage
\appendix
\section{Construction and verification of the certificate}\label{sec:verify}
The proof of Lemma~\ref{lem:win} uses only the displayed rows and
rational arithmetic. We describe the search and two checks to make the
finite parts reproducible.

\paragraph{Finding rows.}
For each branch of the tests in Table~\ref{tab:rows}, form the list
of \(P_{ij},Q_{ij}\) whose sign is nonpositive by that branch and all
previous failed tests. Seek a nonnegative integer combination of the
list. In rows 5 and 6 allow also \(P_{45}\) with coefficient at most
\(D\). The expressions \(A_i,B_i,T_i,J_i,C_i\) are linear in the
weights. Impose \(D=T_6\ge1\) and
\[
 \sum|A_i|\le6D,\qquad \sum|B_i|\le5D/4,\qquad
 \sum|C_i|+\tfrac34|J_0|\le\alpha D,
\]
where \(\alpha=0.92\) in rows 5 and 6 and \(0.96\) elsewhere.
Each absolute value can be replaced by a variable bounded below by
both signs of its argument. Minimizing the sum of the weights gives
a mixed-integer linear search. Feasibility suffices. For the sharper
numerical estimates in the proof we use the actual values in the table.

\paragraph{Checking the coefficients in a second coordinate system.}
Besides the backward substitution \eqref{eq:back}, one can compute all
coefficients by a forward simulation of the benchmark realization.
Take each of the 16 unit vectors in the coordinates
\((v_0,\ldots,v_7,r_0,d_0,\ldots,d_6)\) of \eqref{eq:state}.
Initialize \(x_0=cv_0+r_0,\ w_0=(73v_0-10x_0)/8\).
For \(i=0,\ldots,6\), solve for the input that produces the prescribed
next coordinate and compute
\[
 u_i=(73v_{i+1}-w_i+90x_i)/59,\qquad
 p_i=\gamma_0u_i,\qquad q_i=(x_i+d_i)/\tau_0-p_i .
\]
Advance \(x,w\) by the original realization. For each row, the values
of \(L\) on these vectors, in order, are
\[
 (C_0,\ldots,C_6,D,5J_0/4,B_0/\tau_0,\ldots,B_6/\tau_0).
\]
Here \(5J_0/4\) comes from \(b_0=5r_0/4\). This checks the disturbance
terms as well as the undisturbed coefficient identity.

\paragraph{Checking ties.}
Independently of the order argument, enumerate the ordered partitions
of the eight labels \(\star,0,\ldots,6\). Starting with the empty list,
insert each new label into any existing block or as a singleton in
any gap, including the ends. Deleting the last label reverses its
insertion uniquely. For every resulting partition, select the first
true row and check that each required difference points from a block
to the same or a later block, except for the explicitly allowed
\(P_{45}\). The numbers of partitions selected by rows 1 through 11 are
\[
 \begin{gathered}
 206372,\ 90192,\ 90192,\ 90192,\ 18652,\ 28592,\\
 2792,\ 4616,\ 4020,\ 8808,\ 1407 .
 \end{gathered}
\]
They sum to \(545835\), including \(8!=40320\) orders without ties.
These finite checks supplement the analytic proof.

\end{document}